\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.07in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\tikzset{flowbox/.style={draw,rounded corners=3pt,align=center,text width=4.35cm,minimum height=10mm,inner sep=2pt,font=\small},finish/.style={flowbox,sharp corners},flow/.style={-{Straight Barb[length=4pt,width=4pt]},thin,shorten <=1pt,shorten >=1pt}}
\newcommand{\stage}[2]{\hyperref[sec#1]{\S\ref*{sec#1}\enspace #2}}
\newcommand{\sourcebox}[2]{\hyperlink{cite.#1}{#2}}

\definecolor{citationblue}{RGB}{0,65,184}
\usepackage[colorlinks=true,allcolors=citationblue,bookmarksnumbered=false,bookmarksopen=true,
bookmarksopenlevel=2,pdfpagemode=UseOutlines,
pdftitle={A Dyadic Generalization of Erd\H os Problem 424: Natural Density for the Rule ab - 2\string^k},
pdfauthor={EntropyOutOfEntropy},pdfsubject={An interval coding and a compact group argument}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\sect}[1]{\clearpage\inlineSect{#1}}
\newcommand{\inlineSect}[1]{\refstepcounter{section}\label{sec\thesection}\section*{\thesection\quad #1}\addcontentsline{toc}{section}{\thesection. #1}}
\newcommand{\markit}[2]{\pdfbookmark[2]{#2}{#1}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Zh}{\widehat{\Z}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\p}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\F}{\mathcal F}
\newcommand{\calA}{\mathcal A}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[1]{Abstract}{abstract}
\vspace*{45pt}
\begin{center}
{\LARGE A Dyadic Generalization of Erd\H os Problem 424\\[6pt]
\Large Natural Density for the Rule \(ab-2^k\)\par}
\vspace{8pt}
{\large EntropyOutOfEntropy\par}
\end{center}
\vspace{22pt}
\begin{abstract}
We study a dyadic generalization of \href{https://erdosproblemaday.com/problem/424}{Erd\H os Problem 424}~\cite{Erd424}, which asks about the integers generated from $2$ and $3$ by the rule $ab-1$ for distinct inputs. For each $k\ge1$ we consider the least set containing $3$ and the powers $2,4,\ldots,2^k$ that is closed under taking positive values of $ab-2^k$ at distinct inputs. We propose a proof that its natural density is $2/(3\cdot2^k)$, the upper bound obtained by dividing out the common factor $2^k$ from all but finitely many elements and inspecting the resulting classes modulo six.

The main difficulty is that every available multiplier except $3$ is even. By sorting the multipliers according to their exact $2$-adic valuations, we obtain affine branches whose images partition the odd $2$-adic integers up to a null set. Since the relative measures of these images sum to one, forward invariance of a common section of the limiting density forces equality on each branch. We construct this section from the joint real and profinite distribution of the offsets of return words on six intervals. A second use of the same return process, combined with local constancy along odd integers, rules out a positive density of missing elements in the permitted classes.

\end{abstract}

\sect{Introduction}
For a set $S$ of positive integers write $S(X)=\#(S\cap[1,X])$. In Hofstadter's problem, recorded as \href{https://erdosproblemaday.com/problem/424}{Erd\H os Problem 424}, one starts with $2,3$ and repeatedly adjoins $ab-1$ for distinct elements $a,b$ already obtained. Although reduction modulo three immediately excludes one residue class, it gives little indication of how much of the other two classes the construction reaches. Korsky \cite{Kor} proved that the lower density is positive, and Opwis \cite{Opw} showed that the natural density attains the upper bound $2/3$. We ask how this phenomenon changes when the subtracted constant is a power of two.

Fix an integer $k\ge1$ and put
\begin{equation}\label{eq:seeds}
 c=2^k,\qquad D_c=\{3\}\cup\{2^j:1\le j\le k\}.
\end{equation}
Let $G_c$ be the least set of positive integers containing $D_c$ with the property
\begin{equation}\label{eq:rule}
 a,b\in G_c,\quad a\ne b,\quad ab>c
 \quad\Longrightarrow\quad ab-c\in G_c .
\end{equation}

\markit{main}{Theorem 1.1 (Natural density)}
\begin{theorem}\label{thm:main}
For each fixed $k\ge1$, the set defined by \eqref{eq:seeds} and \eqref{eq:rule} satisfies
\begin{equation}\label{eq:main}
                  G_c(X)=\frac{2X}{3c}+o_c(X).
\end{equation}
\end{theorem}

\markit{examples}{Corollary 1.2 (The shifts 2 and 4)}
\begin{corollary}
With the distinct-input convention of \eqref{eq:rule}, the rules $ab-2$ on the seeds $2,3$ and $ab-4$ on the seeds $2,3,4$ give natural densities $1/3$ and $1/6$, respectively.
\end{corollary}

Keeping only the seeds $2,3$ would give a finite set for every integer $c\ge3$, since the sole candidate for a first output, $6-c$, is already a seed for $c=3,4$ and is nonpositive for $c\ge6$. In the remaining case $c=5$ the new element $1$ yields no further positive output.

\markit{normalize}{Normalization and the upper bound}
\paragraph{Normalization.}
Throughout the paper let
\begin{equation}\label{eq:norm}
 A=\{n\ge1:cn\in G_c\},\qquad U=\{n:n\text{ is odd or }n\equiv2\pmod6\}.
\end{equation}
We claim that
\begin{equation}\label{eq:upper}
                       G_c=D_c\cup cA,\qquad A\subset U .
\end{equation}
To verify \eqref{eq:upper}, observe first that two seed powers of two give a positive output only when their product exceeds $c$, in which case the quotient of the output by $c$ is odd. Pairing $3$ with $2^i$ gives a positive value only for $i=k$ or $i=k-1\ge1$, yielding $2c$ or the seed $c/2$, respectively. Since $c$ itself has quotient one, the induction now reduces to pairing $cn$ with an available input $a$. The new quotient $an-1$ is odd whenever $a$ is even, while for the sole odd input $a=3$ any even quotient is congruent to $2$ modulo six.

\clearpage
Writing $T_a(x)=ax-1$ makes the role of the original set $G_c$ explicit, for it supplies the multipliers acting on $A$ by
\begin{equation}\label{eq:forward}
 n\in A,\quad a\in G_c,\quad cn\ne a
          \quad\Longrightarrow\quad T_a(n)\in A .
\end{equation}
For each $a$ the distinct-input condition excludes at most one argument. In particular, $2,3,4$ are always available as multipliers, with $4=2\cdot3-2$ when $c=2$. The seed $c$ and the identities $2c=3c-c$ and $3c=2(2c)-c$ give $1,2,3\in A$. Starting at $3$ in these normalized coordinates, we may read any word in $T_2,T_3,T_4$ because the unnormalized input starts at $3c>4$ and increases thereafter.

\paragraph{Relation to earlier work.}
We use Korsky's return words twice, first to study a limiting density and later to locate actual integers in $A$. The first use shares with Opwis the idea of comparing many affine images of the same slope at scales selected by an extremal density. The distinction between $A$ and $G_c$ changes what one can do with these images. Even when $n$ is odd, its associated multiplier $cn$ is even, so the supply of large multipliers avoiding all small primes disappears. We retain the power of two in each multiplier and use it to specify the image of a branch. The two reviews below explain this departure in detail.

\markit{strategy}{Structure of the proof}
\paragraph{Structure of the proof.}
Put $\delta=\liminf_{X\to\infty}A(X)/X$ and $\alpha=3\delta/2$, so that $\alpha\le1$ by \eqref{eq:upper}. We first seek scales $X_i\to\infty$ on which every fixed progression contained in $U$ has relative density $\alpha$ in $A$ throughout every fixed rescaling of $[1,X_i]$. Even if $\alpha$ were strictly between zero and one, such uniformity would have a strong consequence. Two progressions related by a legal affine step would have asymptotically equal counts, turning the one-sided implication \eqref{eq:forward} into an equivalence outside a sparse set.

\par\medskip\noindent\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=5.38cm,y=-1.43cm]
\node[flowbox] (n0) at (0,0) {\stage{2}{Return words}\\Common slope $Q^m$};
\node[flowbox] (n1) at (1,0) {\stage{3}{Joint limit}\\Real and finite offsets};
\node[flowbox] (n2) at (2,0) {\stage{4}{Common section}\\All integer layers};
\node[flowbox] (n3) at (1,1) {\stage{5}{Multipliers}\\Prescribed $v_2$};
\node[flowbox] (n4) at (2,1) {\stage{6}{Transfer}\\One branch per valuation};
\node[flowbox] (n5) at (2,2) {\stage{7}{Rigidity}\\Full odd section};
\node[flowbox] (n6) at (1,2) {\stage{8}{Uniform scales}\\Local constancy};
\node[flowbox] (n7) at (0,2) {\stage{9}{Last renewal}\\Nearby odd elements};
\node[finish] (n8) at (0.5,3) {\hyperref[eq:main]{Main theorem}\\$\alpha=1,\quad d(G_c)=2/(3c)$};
\draw[flow] (n0) -- (n1);
\draw[flow] (n1) -- (n2);
\draw[flow] (n1) -- (n3);
\draw[flow] (n2) -- (n4);
\draw[flow] (n3) -- (n4);
\draw[flow] (n4) -- (n5);
\draw[flow] (n5) -- (n6);
\draw[flow] (n0) -- (n7);
\draw[flow] (n7) -- (n8);
\draw[flow] (n6) -- (n8);
\end{tikzpicture}\par\smallskip
\refstepcounter{figure}\small\textsc{Figure \thefigure.} The two uses of the return process in the dyadic proof.\end{minipage}\par\medskip
On odd inputs the two paths in \S\ref{sec8} turn these equivalences into local constancy. We can then test $\alpha$ on a single long interval where the return process places an odd member of $A$ near almost every point. The proportion of missing odd integers there determines $1-\alpha$.

Throughout, Haar measures on compact groups are normalized, and statements about measurable sets and functions are understood up to null sets. Logarithms without a displayed base are natural.

\clearpage
\section*{Korsky's return construction}
\addcontentsline{toc}{section}{Korsky's return construction}
\markit{korwords}{Fixed multipliers and collisions}
Let $A_0$ denote the closure of $\{2,3\}$ under $ab-1$ for distinct inputs. Korsky's proof of positive lower density \cite{Kor} begins by giving up most of the freedom in this operation. One input will always be drawn from the fixed alphabet
\[
 \mathcal D=\{2,3,5,9,14\},\qquad T_a(x)=ax-1,
\]
while the other starts at $17$ and is updated after each step. All the required integers are available, since $5=2\cdot3-1$, $9=2\cdot5-1$, $14=3\cdot5-1$ and $17=2\cdot9-1$. The running input increases from a value larger than every letter, which settles legality for every word at once.

\paragraph{What should be counted?}
Reading $a_1,\ldots,a_r$ in chronological order gives
\[
 T_{a_r}\circ\cdots\circ T_{a_1}(x)=Qx-C,\quad
 Q=\prod_{i=1}^r a_i,\qquad C=\sum_{i=1}^r\prod_{j=i+1}^r a_j .
\]
The recursion $(Q,C)\mapsto(aQ,aC+1)$ gives $0<C<Q$ for a nonempty word. Hence $17Q-C$ lies in $(16Q,17Q)$, and at fixed $Q$ counting values is exactly counting distinct offsets. At a fixed number of letters, however, even the scale varies exponentially, from slope $2^r$ to slope $14^r$. Moreover, the intervals corresponding to two different slopes need not be disjoint. A count of words of length $r$ therefore says little about the number of distinct integers below a given cutoff.

Even after the slope is fixed, two kinds of repetition must be distinguished. Interchanging two adjacent distinct letters preserves the slope and changes the offset, as in
\[
 T_3T_2(x)=6x-4,\qquad T_2T_3(x)=6x-3,
\]
where juxtaposition denotes composition. Such repetitions of the slope are exactly what one wants. But Korsky points out the relation
\[
 T_9T_2(x)=18x-10=T_3T_2T_3(x).
\]
Here even the offsets coincide. Substituting either side into a longer composition preserves the collision, so unique factorization of the slope cannot certify that the words being counted give different maps.

\paragraph{The counting target.}
It suffices to find scales $Q_i\to\infty$ of bounded successive ratio and a constant $\kappa>0$ such that at least $\kappa Q_i$ offsets occur at each $Q_i$. Korsky selects a family of paths on which the map from paths to affine transformations is injective. The paths carry a probability law designed so that at a return of slope $Q$ each individual path costs exactly $1/Q$. This turns the question of retaining a positive fraction of all possible offsets into a question about the probability of a return at a specified scale.

\clearpage
\subsection*{How the interval policy controls the slope}
\addcontentsline{toc}{subsection}{How the interval policy controls the slope}
Korsky partitions $[1/9,1)$ into nineteen half-open intervals $K_i$. The real variable used to code paths in this interval is auxiliary. The integer $17$ enters only when the resulting maps are evaluated. On each interval a policy prescribes a single letter whose image is a union of whole intervals. For example, $K_2=[10/81,1/7)$ admits two choices,
\[
 T_{14}(K_2)=[59/81,1),\qquad T_9(K_2)=[1/9,2/7).
\]
The four policies in \cite[Section 2]{Kor} differ only in their choices on $K_2$, $K_8$ and the pair $K_{13},K_{14}$, with a common choice on that pair. In this order the triples are
\[
 (14,5,3),\quad (9,5,3),\quad (14,3,3),\quad (14,5,2).
\]
Once a policy is fixed, the randomness concerns the destination interval. Indeed, if $a$ is prescribed on $K_i$, then the inverse pieces $(K_j+1)/a$ partition $K_i$ over the permitted destinations. Their relative lengths give the transition probabilities. Multiplying along any permitted path $\gamma$ gives
\[
 p_{ij}=\frac{|K_j|}{a|K_i|},\qquad
 \p(\gamma)=\prod_{t=0}^{r-1}\frac{|K_{i_{t+1}}|}{a_{t+1}|K_{i_t}|}
 =\frac{|K_{i_r}|}{|K_{i_0}|Q_\gamma}.
\]
The cancellation survives changes of policy based on the past. A return of the interval index removes the length ratio, but still leaves many possible slopes.

\paragraph{A second return condition.}
For $Q=2^{\nu_2}3^{\nu_3}5^{\nu_5}7^{\nu_7}$ introduce the imbalance
\[
 H=(\nu_2-31\nu_7,\nu_3-26\nu_7,\nu_5-11\nu_7).
\]
The five increments in alphabet order are the three coordinate vectors, twice the second vector, and $(-30,-26,-11)$. Thus a return to the same imbalance forces the \emph{increment} of the exponent vector to be $m(31,26,11,1)$, even when the initial imbalance is nonzero. Its slope is $q^m$ with $q=2^{31}3^{26}5^{11}7$.

The coefficients are chosen so that the stationary drifts $d_\alpha$ of the four irreducible chains surround zero in their convex hull's interior. For each unit vector $v$ some policy then has $\langle v,d_\alpha\rangle\le-\epsilon$ uniformly in $v$. A policy chosen this way need not help at the very next state. To overcome that difficulty, Korsky holds it fixed for $B$ steps. The finite-state Poisson equation $g_\alpha-P_\alpha g_\alpha=\xi_\alpha-d_\alpha$ for the increment function $\xi_\alpha$ gives
\[
 \E_i(H_B-H_0)=Bd_\alpha+g_\alpha(i)-\E_i g_\alpha(I_B).
\]
The two boundary terms are bounded independently of $B$ and the starting interval, allowing the stationary drift to govern an entire block.

\clearpage
\subsection*{From first returns to distinct integers}
\addcontentsline{toc}{subsection}{From first returns to distinct integers}
At a block boundary with imbalance $h\ne0$, choose a policy minimizing the drift in direction $h/|h|$, breaking ties deterministically. For a block increment $z$ with $|z|\le MB$, the inequality
\[
 |h+z|-|h|\le\langle h/|h|,z\rangle+|z|^2/(2|h|)
\]
bounds the mean change by $-\epsilon B+O(1)+M^2B^2/(2|h|)$. First fixing $B$ large and then excluding a finite ball gives negative drift bounded away from zero. The expected time to reach the ball is finite, and the chain of visits to that finite set has a recurrent class. This gives a joint state $s=(i_*,h_*)$ of finite mean return time at block boundaries \cite[Lemma 2]{Kor}.

\paragraph{Why the selected maps cannot coincide.}
For a first return $\gamma$ write $J_\gamma=G_\gamma^{-1}(K_{i_*})$, where $G_\gamma$ is its affine map. Pulling back the terminal interval traces exactly the prescribed itinerary. Two different first returns cannot be proper prefixes of one another, and at their first disagreement the common history forces the same letter $a$. They enter disjoint intervals $K_j,K_{j'}$, so their inverse pieces under $T_a$ are disjoint. Pulling back through the common prefix preserves disjointness. The same reasoning applies after deleting common initial returns from two concatenations, since visits to $s$ determine the parsing uniquely. If only one concatenation continues, its slope is larger. Otherwise the inverse intervals are disjoint, precluding equality of the maps \cite[Lemma 3]{Kor}.

\paragraph{Why there are enough maps at one slope.}
Let $b_m$ count first returns of slope $q^m$. The path probabilities give $\sum_m b_mq^{-m}=1$, and $\mu=\sum_m m b_mq^{-m}$ is finite because $m$ counts occurrences of $14$ and the mean number of steps is finite. For ordered concatenations put $c_0=1$ and $c_n=\sum_{m=1}^n b_mc_{n-m}$. Dividing by $q^n$ gives the renewal equation with step law $p_m=b_mq^{-m}$. With $d=\gcd\{m:b_m>0\}$, the arithmetic renewal theorem \cite[Chapter XI]{Fel} gives $c_{rd}/q^{rd}\to d/\mu$. Thus for $Q=q^{rd}$ the injectivity argument gives $A_0(17Q)\ge c_{rd}$. If $17Q\le X<17q^dQ$, monotonicity gives $\liminf_{X\to\infty}A_0(X)/X\ge d/(17\mu q^d)$.
\par\medskip\noindent\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=5.38cm,y=-1.45cm]
\node[flowbox] (n0) at (0,0) {\sourcebox{Kor}{Fixed alphabet}\\$2,3,5,9,14$};
\node[flowbox] (n1) at (1,0) {\sourcebox{Kor}{Interval coding}\\Reciprocal slope weights};
\node[flowbox] (n2) at (2,0) {\sourcebox{Kor}{Lemma 3}\\Distinct return maps};
\node[flowbox] (n3) at (0,1) {\sourcebox{Kor}{Four policies}\\Block drift of $H$};
\node[flowbox] (n4) at (1,1) {\sourcebox{Kor}{Lemma 2}\\Finite mean, slopes $q^m$};
\node[finish] (n5) at (2,1) {\sourcebox{Kor}{Theorem 1}\\Renewal at $q^{rd}$};
\draw[flow] (n0) -- (n1);
\draw[flow] (n0) -- (n3);
\draw[flow] (n1) -- (n2);
\draw[flow] (n1) -- (n4);
\draw[flow] (n3) -- (n4);
\draw[flow] (n4) -- (n5);
\draw[flow] (n2) -- (n5);
\end{tikzpicture}\par\smallskip
\refstepcounter{figure}\small\textsc{Figure \thefigure.} Separation counts offsets. Recurrence supplies their total weight.\end{minipage}\par
\clearpage
\section*{Opwis's proof of density two thirds}
\addcontentsline{toc}{section}{Opwis's proof of density two thirds}
\markit{opoffset}{Selecting a slope with bounded multiplicity}
For the original rule, put $U_0=\{n\ge1:n\not\equiv1\pmod3\}$ and $B_0=U_0\setminus A_0$. The problem left by positive lower density is to prove $B_0(X)=o(X)$. Opwis \cite{Opw} uses harmonic analysis twice. Additive characters on finite rings first detect divisibility in a large set of affine images. Much later, Fourier analysis on the real line measures oscillation of the missing-set indicator in the variable $\log n$. The first argument furnishes the multipliers with which the second one operates.

\paragraph{A different way of selecting one slope.}
Keeping Korsky's five letters, Opwis \cite[Proposition 4.1]{Opw} constructs at least $\kappa Q$ offsets at $Q=q_0^n$ for every sufficiently large $n$, where $q_0=2^{24}3^{27}5^{12}7^2$. His tree starts at $(S,N)=(1,3)$, and a node represents both an interval and a map,
\[
 \left[\frac{N}{36S},\frac{N+1}{36S}\right),\qquad
 x\longmapsto Sx-\lfloor N/36\rfloor.
\]
Choosing a letter $a$ gives children $(aS,aN+r)$ for $0\le r<a$, which partition the parent interval. The table of admissible letters ensures that for $j=N\bmod36$ one has $39\le aj$ and $aj+a\le72$. There is then precisely one carry, so
$\lfloor(aN+r)/36\rfloor=a\lfloor N/36\rfloor+1$, as required by composition with $T_a$. At fixed slope, disjoint leaves have distinct $N$, and at most $36$ of them give the same offset. This bounded multiplicity suffices for a lower bound proportional to $Q$.

\paragraph{Stopping by the number of prime factors.}
Stop a branch when $\Omega(S)$ first reaches $65m$, counting prime factors with multiplicity. The overshoot is at most one, and the relative interval lengths $1/S$ sum to one over the leaves. For $\nu=(e_2,e_3,e_5,e_7)$ the three imbalances are
\[
 h_1=2e_2-2e_3+2e_5-9e_7,\quad
 h_2=e_2-2e_3+e_5+9e_7,\quad h_3=e_2-2e_5.
\]
The letter table controls an exponential potential built from $(51/50)^{\pm h_i}$ with positive state-dependent weights. Its mean over the children is bounded by a strict contraction, raised to $\Omega(a)$, times the parent potential plus a constant. Iteration bounds its mass-weighted mean at the stopping line independently of $m$.

At least half the mass therefore has all three imbalances bounded. Together with $\Omega(S)$ these forms determine $\nu$, so the retained vectors are within bounded distance of $m(24,27,12,2)$. Only boundedly many slopes remain, one carrying a fixed positive mass. Appending a common word in $14,2,3,5$ completes its exponents to $(m+O(1))(24,27,12,2)$ with a fixed increase in the index. This multiplies the slope by a bounded factor and acts injectively on the offsets. The tree thus replaces exact first returns by a bounded correction.

\clearpage
\subsection*{Finite Fourier analysis and the supply of multipliers}
\addcontentsline{toc}{subsection}{Finite Fourier analysis and the supply of multipliers}
Choose $X^{1/3}\le Q=q_0^n\le X^{2/3}$ and put $Z=X/Q$. Positive lower density supplies $\mathcal Y\subset A_0\cap(\epsilon Z,Z]$ of size $\gg Z$ for some fixed $\epsilon>0$. With the offset set $\mathcal C$ above, the values $Qy-c$ for $(y,c)\in\mathcal Y\times\mathcal C$ are distinct elements of $A_0$, since $0<c<Q$. Having two dense variables is what makes the following Fourier estimate effective.

\paragraph{Prescribing a residue before sieving.}
Choose a squarefree $P_0$ coprime to six and divisible by $35$, incorporating the small primes to be removed in advance. The two words of slope six have offsets three and four. Concatenating them gives a base-six offset $o$ with digits in $\{3,4\}$. At exponents $2+j\varphi(P_0)$ a change of digit adds $36\bmod P_0$, a unit, so a sufficiently long word can make $6^b x-o$ divisible by $P_0$ for each input residue separately. The lowest two digits still control its residue modulo nine. Since $84=5\cdot17-1\in A_0$, the resulting map
\[
 s(x)=84\bigl(6^b x-o(x\bmod P_0)\bigr)-1
\]
lands in either prescribed class $23,53\bmod54$ and is $-1\bmod84P_0$. The dependence of $o$ on the input is the obstacle to direct separation of $y$ and $c$.

\paragraph{Separating the variables.}
Write $e(t)=\exp(2\pi it)$ and $\widehat D(t)=\sum_{n\in D}e(nt)$. For $(d,6P_0)=1$ detect $d\mid s(Qy-c)$ by additive characters, grouping equal fractions by reduced denominator. With $M=|\mathcal Y||\mathcal C|$ the count becomes
\[
 N_d=\frac1d\left(M+\sum_{\substack{l\mid d\\l>1}}w(l)\right),\quad
 w(l)=\sum_{\xi\bmod l}^{*}\sum_{y,c}e\bigl(\xi s(Qy-c)/l\bigr),
\]
where the star restricts to units. For $u=84\cdot6^b$, the quotient of $e(\xi s(x)/l)$ by $e(u\xi x/l)$ is periodic modulo $P_0$. Its normalized Fourier coefficients have modulus at most one. Expanding that quotient bounds the inner sum by
\[
 \sum_{a\bmod P_0}|\widehat{\mathcal Y}(Q\gamma)|\,|\widehat{\mathcal C}(-\gamma)|,
 \qquad \gamma=u\xi/l+a/P_0.
\]
For $E<l\le2E$ the frequencies $\gamma$ are separated modulo one by at least $(4E^2P_0)^{-1}$. Multiplication by $Q$ collapses exactly $35$ choices of $a$, because $(Q,P_0)=35$. After accounting for this multiplicity the large sieve bounds the two sums of squares by $70Z|\mathcal Y|$ and $2Q|\mathcal C|$ when $4E^2P_0\le\min(Q,Z)$. Cauchy--Schwarz therefore gives $\sum_{l\asymp E}|w(l)|\ll M$ over the indicated coprime moduli \cite[Lemma 5.2]{Opw}.

\clearpage
\subsection*{From the sieve to almost invariant functions}
\addcontentsline{toc}{subsection}{From the sieve to almost invariant functions}
The preceding estimate bounds a whole block of errors by the size of the candidate set, whereas the sifted set has expected size only of order $M/\log X$. The extra saving comes from the coefficients of the lower Brun--Hooley weights. For $\Pi=\prod_{K_0<p\le X^{1/100}}p$ and $V=\prod_{p\mid\Pi}(1-1/p)$ the weighted count is
\[
 \sum_{d\mid\Pi}\lambda_d^-N_d
 =M\sum_{d\mid\Pi}\frac{\lambda_d^-}{d}
 +\sum_{\substack{l\mid\Pi\\l>1}}w(l)
       \sum_{\substack{d\mid\Pi\\l\mid d}}\frac{\lambda_d^-}{d}.
\]
The main term is $\gg MV$, while the last coefficient is $\ll V l^{-3/4}$ once $K_0$ is large. The weights have support up to $X^{0.12}$, within the large-sieve range. Summing over dyadic $l>K_0$ makes the error $O(MV K_0^{-3/4})$. This yields $\gg X/\log X$ multipliers of size comparable to $X$ in each chosen residue class with no prime factor up to $X^{1/100}$ \cite[Proposition 5.1]{Opw}.

\paragraph{Measuring the loss in a one-sided inequality.}
Write $f_0=\ind_{B_0}$ and $F(n)=f_0(3n)$. For $s\in A_0$ congruent to two modulo three and $y\ne s$, one has $f_0(sy-1)\le f_0(y)$. Closure handles $y\in A_0$, and $y\equiv1\bmod3$ forces $sy-1\equiv1\bmod3$. With $r_S(n)=\sum_{s\in S,\,s\mid n}1$ and $m_S=\sum_{s\in S}1/s$, summing off the diagonal squares gives
\[
 f_0(n-1)r_S(n)\le\sum_{s\in S,\,s\mid n} f_0(n/s).
\]
On $W=(N_1,N_2]$ write $|W|=\log(N_2/N_1)$ and $\E_W G=|W|^{-1}\sum_{n\in W}G(n)/n$. The substitution $n=sy$ gives weight $1/s$ and changes the window to $W/s$. For small $s$ the endpoint loss is small, so the defect is controlled by the correlation of $f_0(n-1)$ with $m_S-r_S(n)$.

\paragraph{Why fourth moments enter.}
Combining many rough blocks with comparisons at $2,3,9$, Opwis obtains approximate equality of $F$ and $f_0$ on $U_0$, and approximate invariance of $F$ under doubling and tripling. For $n\not\equiv2\bmod3$ the chain
\[
 F(n-1)\simeq f_0(n-1)\simeq f_0(n/s)\simeq F(n/s)\simeq F(n)
\]
uses a good divisor $s$. For $n\equiv2\bmod3$ the comparison passes through $2n-2,2n-1$. Doubling then extends the unit shift to $h$ at cost $O(1+\log h)$ times the initial error. Feeding these estimates back into the correlation by averaging shifts $54i$ preserves the residue conditions. With $J\asymp\log\log N_1$ blocks, H\"older's inequality and a fourth moment give the error recursion $u\ll J^{-2}+J^{-1/2}(u\log J)^{3/4}$ up to endpoint terms. Thus $u\ll J^{-2}(\log J)^3$, small enough for every fixed power of $\log N_1$ in the shift bound \cite[Proposition 6.1]{Opw}.

\clearpage
\subsection*{Fourier analysis on the logarithmic scale}
\addcontentsline{toc}{subsection}{Fourier analysis on the logarithmic scale}
A bounded shift of $n$ perturbs $\log n$ by $O(1/n)$, whereas multiplication by $s$ translates it by $\log s$. For example, a wave $n^{it}$ changes by at most $|t|h/n$ under a positive shift $h$, yet acquires the factor $s^{it}$ under dilation. Even doubling and tripling can miss a wave when $t\log2$ and $t\log3$ are both close to multiples of $2\pi$. The task is to exploit a large family of dilations without assuming that $F$ is multiplicative.

\paragraph{Choosing the window.}
For fixed small $\eta>0$ let $\beta$ be the limiting supremum of $\E_WF$ over windows with $|W|\ge\eta\log N_1$ and $N_1$ tending to infinity. Choose a window with mean at least $\beta-\delta$, length at most $2.1\eta\log N_1$, and with every eligible window starting beyond $N_1^{1/2}$ of mean at most $\beta+\delta$. A dilation by $s$ of size $N_1^\chi$ now moves a substantial fraction of the window. Extremality supplies the upper bound on the displaced mean that endpoint comparison no longer gives. For the macroscopic families $S$ of \cite[Proposition 7.2]{Opw} this yields
\[
 \E_W\operatorname{bad}_S\le(2\delta+o(1))m_S,\qquad
 \operatorname{bad}_S(n)=\sum_{s\in S,\,s\mid n}|F(n)-F(n/s)|.
\]

\paragraph{Locating the frequency band.}
Take a smooth dyadic partition with bump $g$ supported on $[1,4]$. For an interior dyadic scale $N$ define
\[
 F_N(t)=\sum_n g(n/N)F(n)n^{-1-it},\qquad
 \psi_r(x)=r(1-r|x|)_+ .
\]
The first expression is the Fourier transform of the atomic measure assigning mass $g(n/N)F(n)/n$ to $\log n$. Convolution with $\psi_r$ multiplies it by $\operatorname{sinc}^2(t/(2r))$, where $\operatorname{sinc}(v)=\sin(v)/v$. At $r=N/H'$ the convolution sees only $O(H')$ neighboring integers. Local constancy controls its mean-square difference from $g(e^x/N)F(\lfloor e^x\rfloor)$ for $H'=H_\flat\log N_1$ with $H_\flat$ a fixed large power of $\log N_1$.

Compare this fine smoothing to the coarser scale $\Gamma=N_1^{0.59}$. Plancherel gives the squared $L^2$ distance as
\[
 \frac1{2\pi}\int_{\R}|F_N(t)|^2
 \left|\operatorname{sinc}^2\!\left(\frac{tH'}{2N}\right)-
 \operatorname{sinc}^2\!\left(\frac{t}{2\Gamma}\right)\right|^2\dd t .
\]
Below $N^{0.58}$ both multipliers are close to one, since $N\le N_1^{1.004}$. Above $N/H_\flat$ their decay and the Dirichlet polynomial mean-value bound give $O((\log N_1)^{-4})$ per scale. This leaves the band $N^{0.58}\le|t|\le N/H_\flat$ in \cite[equation (8.1)]{Opw}.

\clearpage
\subsection*{Two families for the high frequencies}
\addcontentsline{toc}{subsection}{Two families for the high frequencies}
The key estimate in \cite[Section 8]{Opw} is
\[
 \sum_{\substack{N\ {\rm dyadic}\\4N_1\le N\le N_2/16}}
 \int_{N^{0.58}\le |t|\le N/H_\flat}|F_N(t)|^2\dd t
 \le (C_\eta\delta+o(1))|W|.
\]
The mean-value theorem alone gives order $|W|$ without the small factor. Opwis gains that factor by extracting a rough divisor in two different ways. For any finite family $S$ of positive harmonic mass, expanding the right side gives the exact identity
\begin{align*}
 F_N(t)&=\frac1{m_S}\sum_{s\in S}s^{-1-it}F_{N/s}(t)
       +\sum_n g(n/N)e_S(n)n^{-1-it},\\
 m_S e_S(n)&=F(n)(m_S-r_S(n))
   +\sum_{s\in S,\,s\mid n}\bigl(F(n)-F(n/s)\bigr).
\end{align*}
Indeed $g((n/s)/(N/s))=g(n/N)$, so the first sum supplies one copy of $F(n/s)$ for each divisor. The square of the last divisor sum is at most $r_S(n)\operatorname{bad}_S(n)$. For the centered divisor term, averaging over nearby integers lets one use the smoothed variance of $r_S$ because $F$ changes so rarely. Lemma 8.2 of \cite{Opw} bounds the integrated error by combining these two estimates.

\paragraph{Where the short factors are small.}
Take $S_\flat$ to be a block of $z$-rough numbers between $z^{100}$ and $z^{200}=H_\flat$, with $z=(\log N_1)^{200000}$. Its integrated squared error summed over scales is $o(|W|)$. Group its elements by $\nu=\lfloor\xi\log s\rfloor$ with $\xi=(\log N_1)^{100}$ and put
\[
 P_\nu(t)=\sum_{s\text{ in cell }\nu}s^{-1-it},\qquad N_\nu=Ne^{-\nu/\xi}.
\]
Replacing $F_{N/s}$ by $F_{N_\nu}$ within a cell costs little in mean square by smoothness of $g$. The main sum now consists of products $P_\nu F_{N_\nu}$. When every $|P_\nu|\le(\log N_1)^{-200}$, Cauchy--Schwarz over the cells saves a power of the logarithm, since each $N_\nu\ge N/H_\flat$ and the mean square of the longer factor integrated over the band is $O(1)$.

\paragraph{How many exceptions can remain?}
For a cell starting at $a$ take the least $k$ with $a^k\ge N$. The coefficients of $P_\nu^k$ count ordered factorizations into $k$ cell elements. Roughness bounds their multiplicity because the product has at most $200k$ prime factors, while the narrow cell keeps all products in $[a^k,2a^k]$. A discrete mean-value bound on this power, followed by a union over cells, confines the exceptional frequencies to at most $N^{0.006}$ unit intervals \cite[Lemma 8.3]{Opw}.

\clearpage
\subsection*{Exceptional frequencies and the return to physical space}
\addcontentsline{toc}{subsection}{Exceptional frequencies and the return to physical space}
On these intervals the first factor may be large. Switching to a macroscopic family $S_\sharp$ between $N_1^{0.45}$ and $N_1^{0.4545}$ makes the remaining polynomial much shorter. Weighted Cauchy--Schwarz bounds the square of the extracted sum by
\[
 \frac1{m_{S_\sharp}}\sum_{s\in S_\sharp}\frac{|F_{N/s}(t)|^2}{s}.
\]
Here extremality controls the integrated squared error by $(C_\eta\delta+o(1))|W|$. For $Y=N/s$ the choices of exponents ensure $Y^{1.03}\le|t|\le Y^{1.86}$ and $N^{0.006}\le Y^{0.012}$. Integration over the exceptional intervals reduces to estimates on separated sets by selecting a maximum in each interval and separating even and odd interval indices.

\paragraph{The gain from averaging translations.}
For a $1$-separated set $\mathcal T$ of at most $Y^{0.012}$ such frequencies, replace each coefficient vector by the average of $H\le\log Y$ translates,
\[
 w_t(n)=\frac1H\sum_{0\le j<H}g((n-j)/Y)(n-j)^{-1-it},
\]
with terms outside the support omitted. Pairing against $F$ changes little on average over scales, by local constancy at shifts $j$. The inner product of two such averages involves $H^2$ pairs of shifts, but only the $H$ diagonal pairs contribute a main term. For the others the oscillating phase contains
$t\log((y-j')/(y-j))$, which varies even if $t=t'$. Opwis estimates the sums by comparison with oscillatory integrals for small $|t-t'|$ and by a second derivative estimate for large separation. The resulting Gram bound \cite[Lemmas 8.4 and 8.5]{Opw} is
\[
 |\langle w_t,w_{t'}\rangle|\ll
 \frac1Y\left(\frac{1}{H(1+|t-t'|)^2}+Y^{-0.015}\right).
\]
The row sum is $O(Y^{-1}(H^{-1}+Y^{-0.003}))$. Schur's test cancels the factor $Y^{-1}$ against the squared norm $O(Y)$ of the restricted coefficient vector. Taking $H$ large and accounting for the translation errors gives the required saving on the exceptional set.

\paragraph{What the Fourier estimate gives.}
Combining the two parts of the band and returning through Plancherel yields, with $\theta(x)=F(\lfloor e^x\rfloor)$ and $\overline F_r(x)=\sum_n F(n)\psi_r(x-\log n)/n$,
\[
 \int_{\log N_1+3}^{\log N_2-3}
 |\theta(x)-\overline F_\Gamma(x)|^2\dd x
 \le (C_\eta\delta+o(1))|W|.
\]
The smoothed function can still vary on long intervals. The point of this estimate is that it now has a known Lipschitz bound, allowing a discrete collection of approximate translation identities to be extended to intervals of shifts.

\clearpage
\subsection*{Slow oscillations and ordinary density}
\addcontentsline{toc}{subsection}{Slow oscillations and ordinary density}
Choose $Y=N_1^{0.4}$, $\ell=\log Y$ and $L=\tau\ell$ with $\tau$ small compared to $\eta$. By extremality the displaced window $\widetilde W=W/Y$ is also nearly extremal, with an additional error of order $\tau/\eta$. Its left endpoint is $N_1^{0.6}$, so the smoothing parameter there is $N_1^{0.354}$. On a trimmed interval $X\subset\log W$ consider
\[
 d(u)=\frac1{|X|}\int_{X-\ell}
 |\overline F_{N_1^{0.59}}(x+u)-\overline F_{N_1^{0.354}}(x)|\dd x .
\]
For a rough family $S\subset[Y,Y^{1+\tau}]$, the two smoothing estimates and the mean of $\operatorname{bad}_S$ make $d(\log s)$ small for a positive fraction of the harmonic mass. Changing variables puts the translation on the smoother function, up to endpoint errors. Consequently a good shift has a neighborhood of width comparable, for fixed tolerance, to $N_1^{-0.354}$. This exceeds the spacing $Y^{-1}=N_1^{-0.4}$ near the lower end. The sieve upper bound limits the harmonic mass in each such cell to $O(N_1^{-0.354}/\log Y)$, so the good cells fill a set $V$ of measure $\gg L$.

\paragraph{From many shifts to every shift.}
Comparing two shifts through the same function on $\widetilde W$ makes differences in $V-V$ approximate periods on $W$, with a small boundary loss. Choose a maximal disjoint family $x_i+V$, $x_i\in[0,L]$. Only boundedly many fit, and maximality makes the closed sets $(x_i+V-V)\cap[0,L]$ cover $[0,L]$. Their intersection graph is connected. Chaining through it bounds the mean translation error for every shift in $[0,L]$ \cite[Lemma 9.2]{Opw}.

To see why the limiting mean must vanish, average $\theta(z)(1-\theta(z+x))$ over $z$ and $0\le x\le L$. Near-invariance makes this average small. On the other hand, positive lower density supplies logarithmic mass $\gg L$ of elements of $A_0$ in each such interval, where $\theta$ vanishes apart from the controlled discrepancy between $F$ and $f_0$. The average therefore bounds a positive multiple of the missing mean from below, up to vanishing errors. This forces $\beta=0$ and gives vanishing logarithmic averages for $f_0$ on long windows.

\paragraph{The final change of weights.}
A fixed dyadic interval is too short for this last conclusion. Opwis \cite[Proposition 10.1]{Opw} takes $J$ separated rough blocks with union $T$, $m_T\gg J$, and compares ordinary counts by the divisor inequality. Writing $b(X)=|B_0\cap(X,2X]|$ gives
\[
 m_T b(X)\le\sum_{s\in T}b(X/s)+O(\sqrt J\,X+m_T).
\]
Reversing the sum on each block bounds it by a long logarithmic sum of missing integers times a sieve factor, hence by $o_J(X)$ for fixed $J$. Taking $X\to\infty$ before $J\to\infty$ gives $b(X)=o(X)$, and dyadic summation yields $d(A_0)=2/3$.

\clearpage
\subsection*{What the two Fourier arguments recover}
\addcontentsline{toc}{subsection}{What the two Fourier arguments recover}
In the diagram below, the first row concerns the distribution of the \emph{multipliers}, whereas the two middle rows concern the distribution of the \emph{missing integers}. The distinction matters because the second analysis consumes the arithmetic information produced by the first.

\par\medskip\noindent\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=5.38cm,y=-1.45cm]
\node[flowbox] (n0) at (0,0) {\sourcebox{Opw}{Proposition 4.1}\\Equal slopes};
\node[flowbox] (n1) at (1,0) {\sourcebox{Opw}{Lemma 5.2}\\Finite Fourier expansion};
\node[flowbox] (n2) at (2,0) {\sourcebox{Opw}{Proposition 5.1}\\Rough multipliers};
\node[flowbox] (n3) at (2,1) {\sourcebox{Opw}{Proposition 6.1}\\Short shifts};
\node[flowbox] (n4) at (1,1) {\sourcebox{Opw}{Proposition 7.2}\\Extremal windows};
\node[flowbox] (n5) at (0,1) {\sourcebox{Opw}{Lemma 8.2}\\Divisor extraction};
\node[flowbox] (n6) at (0,2) {\sourcebox{Opw}{Lemma 8.3}\\Sparse exceptions};
\node[flowbox] (n7) at (1,2) {\sourcebox{Opw}{Lemmas 8.4--8.5}\\Shifted Gram bound};
\node[flowbox] (n8) at (2,2) {\sourcebox{Opw}{Proposition 8.1}\\Logarithmic smoothing};
\node[flowbox] (n9) at (2,3) {\sourcebox{Opw}{Lemma 9.2}\\All shifts up to $L$};
\node[flowbox] (n10) at (1,3) {\sourcebox{Opw}{Proposition 9.1}\\Zero logarithmic mean};
\node[finish] (n11) at (0,3) {\sourcebox{Opw}{Proposition 10.1}\\$d(A_0)=2/3$};
\draw[flow] (n0) -- (n1);
\draw[flow] (n1) -- (n2);
\draw[flow] (n2) -- (n3);
\draw[flow] (n3) -- (n4);
\draw[flow] (n4) -- (n5);
\draw[flow] (n5) -- (n6);
\draw[flow] (n6) -- (n7);
\draw[flow] (n7) -- (n8);
\draw[flow] (n3) -- (n8);
\draw[flow] (n8) -- (n9);
\draw[flow] (n9) -- (n10);
\draw[flow] (n10) -- (n11);
\end{tikzpicture}\par\smallskip
\refstepcounter{figure}\small\textsc{Figure \thefigure.} Opwis uses finite characters for divisibility and real frequencies for smoothing. The final divisor comparison uses the rough multipliers again.\end{minipage}\par\par\bigskip
\paragraph{Three meanings of a small Fourier coefficient.}
In the sieve, a frequency $\xi/l$ detects a bias in the divisibility of the constructed candidates. A single modulus with a large error can be tolerated because the sieve sums errors with weights. The crucial estimate is therefore an average over many denominators, for which separation of rational points allows the two dense factors to be used together.

In the analysis of $F$, a real frequency $t$ measures correlation with a wave in $\log n$. Here the target is integrated squared mass over a band, and even a sparse collection of large values could in principle carry most of that mass. This explains why the large-values argument for the short factors must be followed by a separate estimate for the remaining polynomials at the exceptional frequencies. The eventual output is an approximation by a function with controlled variation, precisely the regularity needed to pass from individual $\log s$ to intervals of shifts.

The finite Fourier inversion in our Lemma~\ref{lem:offsets} has a third purpose. At a \emph{fixed} modulus we condition on the beginning and end of a return word and ask which residue biases can survive the random middle. If two interchangeable strings differ in offset by $\Delta$, the character average acquires a factor
\[
 \tfrac12\bigl(1+\chi(Q^j\Delta)\bigr)
\]
up to a phase, where $j$ counts the remaining digits. Repeated opportunities to exchange strings force decay for every character nontrivial on the subgroup of attainable differences. The modulus stays fixed while the word length grows. This yields a conditional limiting distribution without a large-sieve estimate uniform in growing moduli. The cost is that a finite congruence obstruction can survive, and we must retain its prime coordinates when constructing the common section.

\clearpage
\section*{Where the dyadic argument diverges}
\addcontentsline{toc}{section}{Where the dyadic argument diverges}
Both arguments start with equal-slope affine maps and exploit the small amount of slack in an inclusion at an extremal scale. They differ in the quantity being averaged and in the mechanism that forces the slack to disappear.

\paragraph{The obstruction to using the same sieve.}
In the shift-one problem every element of $A_0$ can itself serve as a multiplier. Here membership of $n$ in $A$ supplies $cn\in G_c$, and taking the quotient by $c$ in the output still leaves the multiplier $cn$ in $T_{cn}$. For $X>2^{100}$ every even multiplier fails the roughness condition in Opwis's Proposition 5.1. Removing the factor $2^{v_2(a)}$ before applying the map would change the slope and there is no closure rule authorizing that replacement. This obstructs a direct application of the sieve statement, without ruling out adaptations of the analytic method.

\paragraph{Where equality comes from.}
Instead of counting divisors near their mean, we track the offsets jointly in a real interval and in finite residue rings. Their limit gives a section common to all scale layers, while a separate covering argument on the primes outside a fixed finite set transfers the action of actual multipliers to limiting branches. The latter step is essential because a single multiplier divisible by an outside prime misses entire residue classes there.

On the odd $2$-adic coordinate a multiplier of valuation $j$ sends every odd input into $v_2(z+1)=j$. The first two images are the classes $1\bmod4$ and $3\bmod8$, with relative measures $1/2$ and $1/4$. Continuing in this way gives disjoint images of total relative measure $\sum_{j\ge1}2^{-j}=1$. Consequently the images of any forward-invariant odd section already account for its entire measure. The identity $T_2^2(x)-T_4(x)=-2$ then removes dependence on the odd prime coordinates, and irrational rotation removes dependence on the scale phase. After this rigidity step the remaining unknown is a single relative density $\alpha$. Local constancy and the last renewal determine it on one long interval, in place of the frequency analysis of logarithmic windows.

\paragraph{Scope of the conclusion.}
What persists is saturation of a congruence bound. Opwis obtains density $2/3$ in the original integers, whereas here $2/3$ is the density \emph{after division by $c$}, with different allowed classes. In particular, if $R_c=\{cn:n\in U\}$, our conclusion can equivalently be written
\[
 \#\bigl((G_c\mathbin{\triangle}R_c)\cap[1,X]\bigr)=o_c(X).
\]
Thus the count in every fixed residue class agrees with that of $R_c$ up to $o_c(X)$, by restriction of the same exceptional set. The assertion is pointwise in $k$ and gives no uniform error term as $k$ grows. Nor does it cover arbitrary shifts or seed sets. Any extension by this route would need replacements for the supply of branches of every valuation, the two equal-slope actions giving translation, and the legal paths used to compare nearby integers. Already at $c=4$, omitting the seed $4$ leaves only $2,3$ and changes the density from $1/6$ to zero.

\sect{A return construction on six intervals}
In Korsky's construction the return condition imposes three linear relations among four prime exponents. Here the slopes involve only $2$ and $3$, so a single imbalance suffices to force the slope of every return to be a power of $24$. We describe the interval coding first and then choose between two policies according to the sign of that imbalance.

Let $K_i=[e_i,e_{i+1})$, $1\le i\le6$, where
\[
 (e_1,\ldots,e_7)=(1/3,4/9,1/2,5/9,2/3,7/9,1).
\]
Choose one of two policies $b=3,4$ and assign the multipliers
$(a_1,\ldots,a_6)=(4,b,3,3,2,2)$. The following table lists the indices of the intervals constituting $T_{a_i}K_i$.
\begin{center}
\begin{tabular}{ccccccc}
\toprule
$i$&1&2&3&4&5&6\\
\midrule
$b=3$&$1$--$5$&$1,2$&$3,4$&$5,6$&$1$--$3$&$4$--$6$\\
$b=4$&$1$--$5$&$6$&$3,4$&$5,6$&$1$--$3$&$4$--$6$\\
\bottomrule
\end{tabular}
\end{center}
If the initial point is uniform on its interval, it remains conditionally uniform on the current interval given the entire history of indices. Indeed, each successive restriction cuts out a subinterval that the chosen affine map sends onto the whole destination interval. This induction allows the policy to depend on the past and gives transition probabilities
\begin{equation}\label{eq:P}
 P^{(b)}_{ij}=\frac{|K_j|}{a_i|K_i|}\ind_{\{K_j\subset T_{a_i}K_i\}}.
\end{equation}

\markit{recur}{Lemma 2.1 (Positive recurrence)}
\begin{lemma}\label{lem:recur}
There is a positive recurrent state of the chain consisting of an interval index and an integer $H$, with increments $1,-3,2$ for the multipliers $2,3,4$, respectively. Use policy $3$ at $H\ge0$ and policy $4$ at $H<0$.
\end{lemma}
\begin{proof}
Let $\xi^{(b)}$ be the vector of increments for policy $b$. Direct substitution into \eqref{eq:P} gives the following identities, where the vectors are treated as columns.
\begin{align*}
 g_3&=(-2/3,-14/3,-22/3,-10/3,-2,0),\\
 g_4&=(15/44,21/11,-173/22,-71/22,-9/22,0),\\
 \xi^{(b)}+P^{(b)}g_b-g_b&=\lambda_b\mathbf 1,\qquad
                  \lambda_3=-1/3,\quad\lambda_4=1/11.
\end{align*}
With $b$ chosen according to $H$, put $V(i,H)=8+|H|+\operatorname{sgn}(H)g_b(i)$. The bounds on $g_b$ ensure that $V$ is nonnegative, while for $|H|\ge4$ a single step preserves the sign of $H$, so the displayed identities bound the conditional mean increment of $V$ above by $-1/11$.

Writing $\tau$ for the first visit to $|H|\le3$ and summing the drift inequality up to $\tau\wedge n$ gives $\E(\tau\wedge n)\le11V(i,H)$. By monotone convergence the same bound holds for $\E\tau$. Since $V$ is bounded on the one-step successors of the finite strip, the conditional mean gaps between successive visits are uniformly bounded. Choose a state in a recurrent class of the finite chain observed at those visits. Its mean return time in the embedded chain is finite, and summing the conditional gap bounds up to that return gives the same finiteness in the original chain.
\end{proof}

\clearpage
\markit{words}{Lemma 2.2 (Return words)}
\begin{lemma}\label{lem:words}
There are an integer $Q=24^d$ with $d\ge1$, an interval $K\subset(0,1)$ of positive length, and a countable family of words $w$ in $T_2,T_3,T_4$ having the following properties.
\begin{enumerate}
\item The map of $w$ is $G_w(x)=Q^{\ell_w}x-C_w$, where $\ell_w\ge1$ and $0<C_w<Q^{\ell_w}$ are integers. The lengths have greatest common divisor one.
\item The intervals $G_w^{-1}K$ partition $K$ up to a null set. The probabilities $Q^{-\ell_w}$ give the lengths finite mean $\mu$.
\item If $R_n$ denotes the set of offsets of concatenations of total length $n$, then distinct such concatenations have distinct offsets, and
\begin{equation}\label{eq:renew}
 u_n:=Q^{-n}|R_n|\longrightarrow1/\mu>0 .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Starting from a positive recurrent state $(i_*,H_*)$ supplied by Lemma~\ref{lem:recur}, take $K=K_{i_*}$ and read the letters along each first-return path. A word of slope $2^v3^z$ changes the imbalance by $v-3z$, so a nonempty return necessarily has slope $24^z$ with $z\ge1$. Its offset lies in $(0,24^z)$, as is seen inductively from the update $(q,C)\mapsto(aq,aC+1)$ upon adjoining a letter on the left.

The inverse image of $K$ along the return is exactly the set of starting points with the specified itinerary. Indeed, tracing any point of the terminal interval backwards visits the stated successive intervals by the full-interval property. Distinct first-return paths first diverge at a transition with a common multiplier, so their inverse intervals are disjoint. Recurrence implies that their union has full measure in $K$. Their probabilities under the uniform distribution on $K$ are the reciprocals of their slopes.

Let $d$ be the greatest common divisor of the return exponents $z$ and set $Q=24^d$, $\ell_w=z/d$. Since $z$ counts occurrences of the letter $3$, the mean length is bounded by the mean return time. Each return restores the uniform law on $K$ even after conditioning on the word just read, so successive words are independent with common probabilities $Q^{-\ell_w}$.

Among concatenations of a fixed total length $n$, no proper prefix can have the same length. At the first disagreement the inverse intervals are disjoint, which for equal slopes forces distinct offsets. As each concatenation has probability $Q^{-n}$, $u_n$ is exactly the probability of a renewal at $n$, including $u_0=1$. Our choice of $d$ makes the length law aperiodic, so \eqref{eq:renew} follows from the arithmetic renewal theorem \cite[Chapter XI]{Fel}.
\end{proof}

In chronological order, concatenation appends digits on the right of the base-$Q$ representation of the offset, allowing leading zeros. Specifically, combining lengths $l,m$ and offsets $C,C'$ gives offset $Q^m C+C'$. This identity separates the real and finite coordinates in the next argument.

\sect{The distribution of the offsets}
The only obstruction to uniformity away from $Q$ comes from congruences shared by all offsets of a given length. Let $D$ be the largest divisor coprime to $Q$ of the gcd of all nonzero differences $C-C'$ with $C,C'\in R_m$ for some common $m$. Such differences exist by \eqref{eq:renew}. Modulo $D$ the permutation induced by a word depends only on its length, giving a homomorphism on the additive semigroup of attainable lengths. Since this semigroup contains every sufficiently large integer, we may extend the homomorphism to $\Z$ by taking quotients of the commuting permutations at differences of lengths. Equality of the cross sums makes this extension well defined, and its image is finite.

Choose $h\ge1$ so that all words of length divisible by $h$ act as the identity modulo $D$. Put
\begin{equation}\label{eq:B}
 B=Q^h,\quad P=\{p\text{ prime}:p\mid QD\},\quad
 Z_Q=\prod_{p\mid Q}\Z_p,\quad Z_P=\prod_{p\in P}\Z_p,\quad W=\prod_{p\notin P}\Z_p .
\end{equation}
Here $\Z_p$ denotes the $p$-adic integers. The profinite integers $\Zh=Z_P\times W$ carry the product of normalized Haar measures. Their projections to finite residue rings are uniform. In this paper $Z_Q=\Z_2\times\Z_3$. The extra primes in $P$ account for the possible obstruction $D$.

\markit{offsets}{Lemma 3.1 (Joint distribution of the offsets)}
\begin{lemma}\label{lem:offsets}
Let $C$ be uniform on $R_{hn}$. For every fixed $M$ coprime to $Q$ and divisible by $D$, the three variables
\begin{equation}\label{eq:three}
           C/B^n,\qquad -C\text{ in }Z_Q,\qquad -C\bmod M
\end{equation}
converge jointly in distribution to independent variables. The first is uniform on $K$, the second has a distribution $\beta$ with bounded Haar density, and the third is uniform on the subgroup $D\Z/M\Z$.
\end{lemma}
\begin{proof}
For prescribed initial and final lists of return words of combined length $s<hn$, the probability of observing both lists is the product of the individual word probabilities multiplied by $u_{hn-s}/u_{hn}$. This ratio tends to one by \eqref{eq:renew}, giving independent limiting lists for any fixed numbers of words at the two ends. There is no loss of mass in passing to these countable families, since the limiting probabilities sum to one.

The first $l$ words determine $C/B^n$ up to an error at most $Q^{-l}$. A uniform starting point in $K$ with these same initial words lies within $Q^{-l}$ of the same prefix value, by the inverse interval construction. The last $l$ words determine $C\bmod Q^l$. Thus the two end distributions converge independently as asserted. Every residue class modulo $Q^l$ contains at most $B^n/Q^l$ possible offsets when $hn\ge l$. Its limiting probability is at most $\mu Q^{-l}$ by \eqref{eq:renew}. These classes generate the topology of $Z_Q$, proving the density bound.
\clearpage
\markit{mix}{Mixing at primes outside the slope}
It remains to control the middle of a word. Fix the two end lists and an additive character $\chi$ modulo $M$ nontrivial on $D\Z/M\Z$. By the definition of $D$, there are two strings of the same length $l_0$ whose offsets differ by $\Delta$ with $\chi(\Delta)\ne1$. Otherwise the order of the character, coprime to $Q$, would divide $D$.

To sample the middle, take independent return words conditioned on a renewal at $m=hn-s$. Before imposing the conditioning, group the words by stopping each time the accumulated length since the previous stop first reaches or exceeds $l_0$. The groups are then independent with the same law, and either selected string forms exactly one group of probability $Q^{-l_0}$, regardless of the number of return words it contains.

Fix $J$. The probability that the first $J$ groups have not ended strictly before $m$ tends to zero as $n\to\infty$. On the complementary event, replacing one selected string by the other does not change the length of that group or the event of a renewal at $m$. Nor does it change the length of the suffix following any other group. Conditional on the locations of the selected groups, all other groups and the remaining tail, the choices between the two strings are independent fair choices.

If there are $j$ digits after a selected group, swapping its two possible values changes the total offset by $Q^j\Delta$. Thus each such group contributes a factor of modulus at most
\begin{equation}\label{eq:rho}
           \rho=\max_{j\ge0}\frac{|1+\chi(Q^j\Delta)|}{2}<1 .
\end{equation}
The maximum is over finitely many values because $Q$ is a unit modulo $M$. None equals one, since multiplication by $Q^j$ is invertible modulo the order of $\chi$.

Put $b=2Q^{-l_0}$. Before dividing by the probability of the renewal at $m$, the character expectation with the renewal indicator inserted has modulus at most
\[
                         (1-b+b\rho)^J+o(1).
\]
Indeed, on the event that all $J$ groups finish before $m$, the bound is $\rho^N$ with $N$ the number of selected groups. Dropping the renewal indicator in this nonnegative bound lets us average under the original binomial law with parameters $J,b$. After division by $u_m$, letting $n\to\infty$ and then $J\to\infty$ gives zero for every such character.

Characters trivial on $D\Z/M\Z$ take the constant value one on the full offset because the total length is $hn$. Fourier inversion now gives the uniform law on that subgroup for each fixed choice of end lists. Approximation by the end lists yields the joint convergence in \eqref{eq:three}.
\end{proof}

\paragraph{Why the modulus $D$ is kept.}
In what follows we need only that the surviving congruence restrictions involve a fixed finite set of primes, so the precise value of $D$ will play no role.

\sect{A common set at all scales}
View $U$ as a clopen subset of $\Zh$ of measure $2/3$. Along a subsequence of $Y_i\to\infty$ with $A(Y_i)/Y_i\to\delta$, we have locally on $(0,\infty)\times\Zh$
\begin{equation}\label{eq:weak}
     \frac{1}{Y_i}\sum_{n\in A}\delta_{(n/Y_i,n)}
                     \ \longrightarrow\ f(x,z)\dd x\dd z,\qquad 0\le f\le\ind_U .
\end{equation}
Progression counts give product measure in the limit for the sum over all integers $n\ge1$. Domination thus gives \eqref{eq:weak} by diagonal extraction and bounds the mass near $0$ on $(0,\eps)$ by $\eps$, whence
\begin{equation}\label{eq:min}
 \int_{0<x<1}f=\delta,\qquad \int_{0<x<t}f\ge\delta t\quad(t>0).
\end{equation}
For every fixed $a\in G_c$ we have
\begin{equation}\label{eq:mono}
                         f(ax,az-1)\ge f(x,z)\quad\text{a.e.}
\end{equation}
By \eqref{eq:forward} the discrete pushforward loses at most one atom, and the displacement $-1/Y_i$ from $ax$ vanishes against continuous compactly supported tests. Real expansion by $a$ cancels Haar contraction by $1/a$ on $\Zh$, giving \eqref{eq:mono} simultaneously for all words by countability and nonsingularity.

Represent $\T=\R/\Z$ by $0\le\theta<1$. Fix $0<\lambda<1$ and set
\[
 E_j=\{(\theta,z):f(B^{j+\theta},z)>\lambda\},\qquad H=\bigcap_{j\in\Z} E_j.
\]
\markit{common}{Lemma 4.1 (A common set at every scale)}
\begin{lemma}\label{lem:common}
If $\limsup_{n\to\infty}|E_{-n}|>0$, then $H$ contains $L_0\times W$ for some $L_0\subset\T\times Z_P$ of positive measure.
\end{lemma}
\begin{proof}
Project the restriction of product measure to $E_{-n}$ onto $(\theta,z\bmod D)$. Choose a subsequence along which the projected measures converge weakly to a nonzero measure $\eta$. For fixed $j\in\Z$ put $m=n+j>0$. Average the pushforwards of the original restrictions under
\[
               (\theta,z)\longmapsto(\theta,B^m z-C),\qquad C\in R_{hm}.
\]
By \eqref{eq:mono} these measures are carried by $E_j$, and their supports in the residue coordinate occupy distinct classes modulo $B^m$. Since each pushforward has density at most $B^m$, disjointness bounds the density of the average by $1/u_{hm}$.

The limit uses $\eta$ for phase and residue modulo $D$, independently $\beta$ on $Z_Q$, and conditional Haar measure elsewhere given that residue. Indeed, on any finite quotient the part supported on primes dividing $Q$ eventually divides $B^m$. Enlarge the complementary modulus to a multiple of $D$. By Lemma~\ref{lem:offsets}, translation of the uniform subgroup law by $B^mz$ retains only $z\bmod D$, since $B^m\equiv1\bmod D$. Convergence is uniform over the finitely many input residues.

This law is independent of $j$ and gives $E_j^c$ mass zero by $L^1$ approximation of its indicator using the uniform density bound. Its density is positive on a product $L_0\times W$ of positive measure, which therefore lies in every $E_j$ up to a countable union of null sets.
\end{proof}

\sect{Multipliers of prescribed valuation}
Assume the hypothesis of Lemma~\ref{lem:common}. For $w\in W$ let $H_w$ denote the section of $H$ at $w$, and define
\[
 L=\{(\theta,v)\in\T\times Z_P:(\theta,v,w)\in H
                                      \text{ for almost every }w\in W\}.
\]
Then $|L|>0$. Taking all integer layers in \eqref{eq:mono} shows that $H$ is forward invariant under
\begin{equation}\label{eq:skew}
       (\theta,z)\longmapsto(\theta+\log_B a,az-1),\qquad a\in G_c .
\end{equation}
The integer carry in the real phase merely changes the layer index. The same forward inclusion holds for $L$ whenever $a$ has no prime divisors outside $P$, because the action on $W$ is then an invertible Haar-preserving map.

For $b=(\phi,r)\in\T\times Z_P$ write
\[
       F_b(\theta,v)=(\theta+\phi,rv-1),\qquad
       b(a)=(\log_B a\bmod1,a_P),
\]
where $a_P$ denotes projection onto $Z_P$. The notation $v_p(r)$ refers to the valuation of the $p$-coordinate.

\markit{families}{Lemma 5.1 (Families in each valuation class)}
\begin{lemma}\label{lem:families}
For each fixed $j>k$ there are pairwise disjoint finite sets $\calA_n\subset G_c$, with $a\asymp_j B^n$ for $a\in\calA_n$, such that
\begin{equation}\label{eq:distrib}
 B^{-n}\sum_{a\in\calA_n}\delta_{(b(a),a_W)}
                 \longrightarrow \sigma\times\mathrm{Haar}_W .
\end{equation}
Here $\sigma$ is a nonzero finite measure on $\T\times Z_P$ supported on the set where $v_2(r)=j$ and $v_p(r)=0$ for all odd $p\in P$.
\end{lemma}
\begin{proof}
For a fixed $t=j-k\ge1$, the inputs $x=3B^n-C$ with $C\in R_{hn}$ all belong to $A$ because we may read the corresponding words starting at $3$. We seek a single word $D_*$ such that, on a positive proportion of these inputs, the multiplier
\begin{equation}\label{eq:bigmult}
                        a=cD_*(x)\in G_c
\end{equation}
has the prescribed valuations. The multiplier $c$ in \eqref{eq:bigmult} accounts for $k$ powers of two.

The final letter will be $T_3$. Just before it we require the odd class $y$ determined by
\[
                       3y\equiv1+2^t\pmod{2^{t+1}} .
\]
Applying $T_2^{t+1}$ first sends every input to $1$ modulo $2^{t+1}$, after which a single $T_4$ switches the class modulo four if the target is $3$ modulo four. Within the chosen class the iterates of $T_3^2(y)=9y-4$ reach all the required residues, as follows from the identity valid for $m\ge1$,
\begin{equation}\label{eq:val}
 v_2\big((T_3^2)^m(y)-y\big)=v_2\big((9^m-1)(2y-1)/2\big)=2+v_2(m).
\end{equation}
For odd $m$, $v_2(9^m-1)=3$, and doubling the exponent increases this valuation by one. Thus the orbit modulo $2^{t+1}$ has the requisite $2^{t-1}$ elements. This fixes a suffix independent of the input. Its final $T_3$ ensures that the output is also a unit at $3$.

Let $M_*=\prod_{p\in P\setminus\{2,3\}}p$. By Lemma~\ref{lem:offsets} we can restrict $x$ to one residue modulo $M_*$ of positive limiting mass. The suffix is a permutation modulo $M_*$. The permutations $T_2,T_3$ generate a transitive group on these residues, since $T_2T_3$ and $T_3T_2$ differ by one and inverses of finite permutations are positive powers. Hence a fixed prefix can be used to make the output of the suffix $1$ modulo $M_*$. If $M_*=1$ there is nothing to arrange. All words are legal for large $n$.

Take the images under \eqref{eq:bigmult} of the restricted inputs as $\calA_n$. They are disjoint because the intervals $(2B^n,3B^n)$ are disjoint and the word is fixed and injective. To verify \eqref{eq:distrib}, first use Lemma~\ref{lem:offsets} for $3B^n-C$. On $Z_Q$ the term $3B^n$ tends to zero. Away from $Q$, the residue modulo $D$ is fixed at $3$ and the $W$ coordinate has limiting Haar law independent of the other coordinates. The real phase is determined in the limit by $\log_B(3-C/B^n)$ modulo one. Restricting the input class affects only the coordinates in $P$. The fixed affine map in \eqref{eq:bigmult} translates the limiting real phase by a constant and preserves Haar measure on $W$, since its slope has no prime factors there. Finally $|R_{hn}|/B^n\to1/\mu$, giving a nonzero limit.
\end{proof}

\inlineSect{Transferring full sections to limiting multipliers}
The passage from actual multipliers to limiting ones requires some care. Whenever a prime outside $P$ divides $a$, the image $aW-1$ in \eqref{eq:skew} misses whole residue classes. We therefore fix the target section first and allow the approximating multipliers to depend on that section.

\markit{transfer}{Lemma 6.1 (One branch for each valuation)}
\begin{lemma}\label{lem:transfer}
For every $j\ge1$ there is $b_j=(\phi_j,r_j)$ such that
\begin{equation}\label{eq:branch}
 F_{b_j}L\subset L,\qquad v_2(r_j)=j,\qquad v_p(r_j)=0\quad(p\in P,\ p\ne2).
\end{equation}
We may take $b_1=b(2)$ and $b_2=b(4)$.
\end{lemma}
\begin{proof}
For $j=1,2$ and for $j\le k$ use $2^j\in G_c$ and the observation following \eqref{eq:skew}. In all remaining cases, fix $j>k$ and use Lemma~\ref{lem:families}. Fix $b\in\supp\sigma$ and an open neighborhood $V$ of $b$.

\smallskip\noindent\emph{A random divisor.}
Give $w=(w_p)_{p\notin P}\in W$ Haar law. For integers $y\ge2$ put
\[
 d_y=\prod_{\substack{p\le y\\p\notin P}}p^{v_p(w_p+1)} .
\]
All the valuations are almost surely finite. If $a\in\calA_n$ and $a\le y$, its part supported on $P$ is precisely $2^j$. Independence gives
\begin{equation}\label{eq:dy}
 \p(d_y=a/2^j)=\frac{2^j}{a}
                       \prod_{\substack{p\le y\\p\notin P}}(1-1/p).
\end{equation}
Let $J$ prescribe the exact values of $v_p(w_p+1)$ at finitely many primes outside $P$. The corresponding conditions on the valuations of $a_W$ describe a clopen set of Haar measure $\p(J)$, since translation by one preserves Haar measure. By the open-set lower bound in \eqref{eq:distrib}, for all sufficiently large $n$ at least
\[
                 \tfrac12\sigma(V)\p(J)B^n
\]
members $a$ of $\calA_n$ have $b(a)\in V$ and these valuations. The starting index may depend on $J$.

Choose $C_0$ such that $a\le C_0B^n$ throughout. Sum \eqref{eq:dy} over the indicated elements of the batches with $C_0B^n\le y$. These events are disjoint and, for $y$ beyond the primes specified by $J$, each implies $J$. Each batch contributes at least
\[
       \frac{2^{j-1}\sigma(V)}{C_0}\prod_{\substack{p\le y\\p\notin P}}(1-1/p)
\]
to the conditional probability given $J$. There are asymptotically $\log y/\log B$ such batches. The elementary product bound proved in \hyperref[app:product]{Appendix A} yields
\begin{equation}\label{eq:conditional}
 \liminf_{y\to\infty}\p\left(2^j d_y\in\bigcup_n\calA_n,\
             b(2^jd_y)\in V\ \middle|\ J\right)\ge c_V>0 ,
\end{equation}
where $c_V$ is independent of $J$.

\markit{almostsure}{Almost sure approximation}\smallskip\noindent\emph{Almost sure approximation.}
Let $E$ denote the event that \eqref{eq:conditional} occurs infinitely often, so that $\p(E\mid J)\ge c_V$ for every such cylinder $J$. Revealing valuations in increasing order of primes outside $P$ gives a filtration $\F_m$ whose atoms, up to a null set, are countably many cylinders of this kind. Thus $\E(\ind_E\mid\F_m)\ge c_V$ almost surely for every $m$. Since these valuations determine $E$, the upward convergence theorem \cite[Chapter 14]{Wil} gives $\ind_E\ge c_V$ almost surely, forcing $\p(E)=1$. Applying this conclusion to a countable neighborhood base at $b$ gives, for almost every $w$, multipliers $a=2^jd_y$ along which $b(a)\to b$.

\smallskip\noindent\emph{Passage to sections.}
For each fixed multiplier $a$ just considered, \eqref{eq:skew} and Fubini's theorem give
\begin{equation}\label{eq:fiber}
                 F_{b(a)} L\subset H_w\quad\text{for a.e. }w\in aW-1 .
\end{equation}
Indeed, $L\times W$ lies in $H$ modulo a null set. Its image is $F_{b(a)}L\times(aW-1)$, and $w'\mapsto aw'-1$ sends Haar measure to normalized restriction on $aW-1$. Both maps are injective and scale the measures of images by fixed positive factors.

All the multipliers under consideration form a countable set, so their exceptional null sets may be discarded at once. If $a=2^jd_y$, then $w\in aW-1$ by the definition of $d_y$. For almost every $w$, \eqref{eq:fiber} therefore holds along the approximating sequence chosen for this $w$.

Finally, when $b(a)\to b=(\phi,r)$ within the prescribed valuation class, $F_{b(a)}=F_b\circ U_a$, where $U_a$ translates phase by $\log_B a-\phi$ and multiplies the finite coordinate by the unit $a_P/r$. These maps tend uniformly to the identity and preserve measure. Approximation by continuous functions gives $\ind_{U_a L}\to\ind_L$ in $L^1$. The fixed image map $F_b$ scales measure by $2^{-j}$, so $\ind_{F_{b(a)}L}\to\ind_{F_bL}$ in $L^1$ as well. It follows that $F_b L\subset H_w$ for almost every $w$. Fubini's theorem gives $F_b L\subset L$, as required.
\end{proof}

\sect{A partition of the odd integers}
\markit{full}{Proposition 7.1 (Full measure on the allowed set)}
\begin{proposition}\label{prop:full}
If $\limsup_{n\to\infty}|E_{-n}|>0$, then $H=\T\times U$ modulo null sets.
\end{proposition}
\begin{proof}
Write $L_o$ for the part of $L$ with odd $2$-adic coordinate. It has positive measure since $F_{b(2)}$ sends $L$ into $L_o$ and scales measure by $1/2$. Put $S_j=F_{b_j}$ with $b_j$ as in Lemma~\ref{lem:transfer}. The image of the entire odd space under $S_j$ consists exactly of those points with
\begin{equation}\label{eq:shell}
                             v_2(z_2+1)=j .
\end{equation}
As the other local multipliers are units and the phase undergoes a translation, \eqref{eq:shell} imposes the only restriction on the image. These shells partition the odd space apart from $z_2=-1$, a null set. Combining the image factor $2^{-j}$ with \eqref{eq:branch} gives
\[
                 S_j L_o\subset L_o,\qquad
                 \sum_{j\ge1}|S_j L_o|=\sum_{j\ge1}2^{-j}|L_o|=|L_o|.
\]
Consequently these images partition $L_o$ modulo null sets. Injectivity and disjointness imply $\ind_{L_o}\circ S_j=\ind_{L_o}$ almost everywhere on the odd space for each $j$.

Let $Y=\T\times\prod_{p\in P\setminus\{2\}}\Z_p$, and integrate $\ind_{L_o}$ over the odd $2$-adic coordinate with conditional probability measure to obtain $g$ on $Y$. Write $s_j$ for the induced invertible measure-preserving map on $Y$. Integration over the partition gives
\begin{equation}\label{eq:harmonic}
           g=\sum_{j\ge1}2^{-j}g\circ s_j,\qquad
           \sum_{j\ge1}2^{-j}\|g\circ s_j-g\|_2^2=0.
\end{equation}
Expanding the squares gives the second identity, whose nonnegative summands force invariance of $g$ under every $s_j$. For $s_1^2$ and $s_2$ the phase translations agree, whereas the actions on the odd prime coordinates are $z\mapsto4z-3$ and $z\mapsto4z-1$, respectively. Thus $s_2\circ(s_1^2)^{-1}$ translates those coordinates simultaneously by $2$. Since the diagonal copy of $2\Z$ is dense in their product by the Chinese remainder theorem, continuity of translation in $L^2$ leaves $g$ dependent only on the phase. Invariance under $s_1$ now makes it constant, for $\log_B2$ is irrational when $B=24^{dh}$.

To recover the indicator from its average, consider the images of the odd $2$-adic coordinate under all words of $m$ branches. These residue classes have diameter at most $2^{-m}$ and partition the odd coordinate up to a null set. On each class the conditional mean at fixed $Y$ coordinate is $g$ composed with the inverse action of the word on $Y$, hence has the same constant value. As the partitions refine and generate the full $2$-adic information, conditional expectation convergence gives that constant for $\ind_{L_o}$ itself. Positivity of $|L_o|$ forces the value one.

Finally $T_3$ maps the full odd part of $Z_P$ onto the even part congruent to $2$ modulo $3$. The phase translation is onto and $3$ is a unit on $W$. By \eqref{eq:skew}, $H$ contains all of $\T\times U$ modulo null sets. The reverse inclusion follows from \eqref{eq:weak}.
\end{proof}

\sect{Uniform scales and local constancy}
\markit{scales}{Lemma 8.1 (Uniformity on progressions)}
\begin{lemma}\label{lem:scales}
There is a sequence $X_i\to\infty$ such that, for every fixed $t>0$, every modulus $m\ge1$ and every residue $r$,
\begin{equation}\label{eq:scales}
 \frac{\#\{n\in A:n\le tX_i,\ n\equiv r\bmod m\}}{X_i}
           \longrightarrow t\alpha\,|U\cap(r+m\Zh)|.
\end{equation}
\end{lemma}
\begin{proof}
For $\alpha<\lambda<1$, a positive upper limit of $|E_{-n}|$ would imply $f\ge\lambda$ almost everywhere on $(0,\infty)\times U$ by Proposition~\ref{prop:full}. This contradicts \eqref{eq:min}. Hence $|E_{-n}|\to0$ for each such $\lambda$. For any fixed $T>0$ we have
\[
        f(B^{-n}x,z)\longrightarrow \alpha\ind_U(z)
                 \quad\text{in }L^1((0,T)\times\Zh).
\]
Indeed, after removing a short interval next to zero, only finitely many translates of the phase layer are involved and the change of variable has bounded Jacobian on each. Taking $\lambda$ down to $\alpha$ shows that the positive excess has integral tending to zero. When $\alpha=1$ this excess is already zero. The full integral is at least $\delta T$ by \eqref{eq:min}, so the negative deficit also tends to zero.

For fixed $n$, the limit in \eqref{eq:weak} with $Y_i$ replaced by $Y_i/B^n$ has density $f(B^{-n}x,z)$. Diagonalize over rational endpoints and finite residue classes, choosing $X_n=Y_{i(n)}/B^n\to\infty$. Approximation by rational endpoints gives \eqref{eq:scales}.
\end{proof}

\markit{shifts}{Lemma 8.2 (Local constancy on odd inputs)}
\begin{lemma}\label{lem:local}
For fixed $T,L>0$, the number of odd integers $n\le TX_i$ for which some positive odd $n'$ with $|n'-n|\le L$ has $\ind_A(n')\ne\ind_A(n)$ is $o(X_i)$.
\end{lemma}
\begin{proof}
Write $I=\ind_A$. For two sequences indexed by $n$, write $\sim$ if they differ at $o(X_i)$ places in $[1,TX_i]$ for every fixed $T$. This relation permits substitution of integer affine forms of positive slope, ignoring finitely many nonpositive inputs.

Let $u(n)$ be such a form taking values in $U$. For every fixed $a\in G_c$ we have
\begin{equation}\label{eq:equiv}
                          I(u(n))\sim I(au(n)-1).
\end{equation}
Since both affine forms trace complete progressions in $U$, \eqref{eq:scales} gives $\alpha TX_i+o(X_i)$ for each indicator sum over $1\le n\le TX_i$. The inequality supplied by \eqref{eq:forward} fails at most once, so the difference of these sums controls the number of disagreements up to a bounded error. In particular, whenever $au=bv$ with $a,b\in G_c$ and $u,v$ allowed forms, comparison with the common output $I(au-1)$ gives $I(u)\sim I(v)$.

\clearpage
\markit{paths}{The two affine paths}
Put $F(n)=I(2n-1)$. Using $T_2$ on the odd inputs gives $F(2n-1)\sim F(n)$. To obtain $F(2n)\sim F(n)$, we use the two paths
\begin{align}
 I(4m-3)&\sim I(2m-1)\sim I(8m-5), \label{eq:path1}\\
 I(4m-1)&\sim I(12m-3)\sim I(6m-1)
             \sim I(24m-4)\sim I(8m-1). \label{eq:path2}
\end{align}
The first path applies $T_2$ and $T_4$ to the same input $2m-1$. For the first step of \eqref{eq:path2} use
\[
                 (3c)(4m-1)=c(12m-3),\qquad c,3c\in G_c .
\]
After applying $T_2(6m-1)=12m-3$, the comparison between $6m-1$ and $24m-4=4(6m-1)$ calls for two available multipliers in ratio four. For $k\ge2$ these are $2c$ and $c/2$, whereas for $k=1$ we may use $16$ and $4$ because $6=2\cdot4-2$ and $16=3\cdot6-2$. The identity $T_3(8m-1)=24m-4$ completes the path. Both paths stay within $U$, since the only even form, $24m-4$, is $2$ modulo six.

The endpoints of \eqref{eq:path1} correspond to $n=2m-1$ and those of \eqref{eq:path2} to $n=2m$. We have proved
\begin{equation}\label{eq:dyadic}
                          F(2n-1)\sim F(n)\sim F(2n).
\end{equation}
For each fixed $j\ge1$, iterate \eqref{eq:dyadic} along the $2^j$ possible paths. On the aligned block $(2^j(m-1),2^jm]$, the values agree with $F(m)$ apart from a total of $o(X_i)$ exceptional positions across all blocks in the range. It follows that
\[
     \limsup_i\frac1{X_i}\#\{n\le TX_i:F(n)\ne F(n+1)\}\le T2^{-j}.
\]
Here block boundaries contribute at most one difference each, and each exceptional position contributes at most two. Let $j\to\infty$ and take a finite union over the required shifts.
\end{proof}

\paragraph{The case $c=4$.}
For $c=4$ the central comparison in the second path is
\[
                      8(6m-1)=2(24m-4).
\]
All the multipliers needed in the path are available from $2,3,4$, since $8=3\cdot4-4$ and $12=2\cdot8-4$. This illustrates why the comparison uses the set $G_c$ of actual multipliers, even though $I$ tests membership in the normalized set $A$.

\sect{The last renewal and the density}
\markit{proofmain}{Proof of Theorem 1.1}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $N=N_i=\lfloor\log_Q X_i\rfloor$ along the sequence of Lemma~\ref{lem:scales}. Start at a uniform point $v\in K$ and read return words as in Lemma~\ref{lem:words}. Let $s$ be the last renewal time at or before $N$, counting zero as a renewal, and put $l=N-s$. If $\ell$ denotes a single word length, then
\begin{equation}\label{eq:tail}
   \p(l>L)=\sum_{j=L+1}^N u_{N-j}\p(\ell>j)
       \le\sum_{j>L}\p(\ell>j)=:\eps_L\longrightarrow0 .
\end{equation}
Indeed, a renewal at $N-j$ is the last one precisely when the next length exceeds $j$. The bound is uniform in $N$ because $\E\ell<\infty$.

At that last renewal we have $Q^s v-C\in K\subset(0,1)$, including $C=0$ for $s=0$. Apply the same word to the normalized seed $3$. This gives
\begin{equation}\label{eq:seed}
                  m=3Q^s-C=\lceil Q^s(3-v)\rceil\in A .
\end{equation}
On $l\le L$, append a word containing $3dl$ letters $2$ and $dl$ letters $3$, whose slope is $Q^l$. Its offset belongs to $[0,Q^l)$, as does the rounding error from \eqref{eq:seed} after multiplication by $Q^l$. The resulting $m'\in A$ satisfies $|m'-Q^N(3-v)|\le Q^L$. One last application of $T_2$ gives an odd integer in $A$ with
\[
                       |(2m'-1)-2Q^N(3-v)|\le2Q^L+1 .
\]
This last step is necessary because Lemma~\ref{lem:local} only compares odd inputs.

The variable $2Q^N(3-v)$ is uniform on $J_i=2Q^N(3-K)$, an interval in $[0,6X_i]$ of length at least $2|K|X_i/Q$. By \eqref{eq:tail}, except on a set of relative length at most $\eps_L$, each point of $J_i$ lies within $2Q^L+1$ of an odd member of $A$.

Associate to each missing odd integer $n\in J_i$ the interval $[n,n+1)$. Whenever this interval meets the good set, an odd member of $A$ lies within $2Q^L+2$ of $n$, a possibility that Lemma~\ref{lem:local} allows for only $o(X_i)$ integers at fixed $L$. The remaining intervals are disjoint and lie in the exceptional set up to an endpoint loss. Dividing by $|J_i|$ therefore bounds the upper limiting count of missing odd integers per unit length by $\eps_L$, which tends to zero as $L\to\infty$.

On the other hand, \eqref{eq:scales} with modulus two gives $(1-\alpha)/2$ for this same limit. To justify its use with moving endpoints, pass to a subsequence on which both endpoints divided by $X_i$ converge and sandwich them between fixed normalized endpoints. The lower bound on $|J_i|/X_i$ keeps the limiting interval nondegenerate. Hence $\alpha=1$, and \eqref{eq:upper} gives density $2/3$ for $A$. Substituting into $G_c(X)=A(X/c)+O_c(1)$ proves \eqref{eq:main}.
\end{proof}

\clearpage
\phantomsection\section*{Appendix A.\quad The elementary product estimate}\label{app:product}
\addcontentsline{toc}{section}{Appendix A. The elementary product estimate}
We give the weaker direction of the classical Mertens product estimate needed in \eqref{eq:conditional}. For $y\ge3$,
\[
                         \prod_{p\le y}(1-1/p)\gg\frac1{\log y}.
\]
Put $s=1+1/\log y$. Each prime in $(n,2n]$ divides $\binom{2n}{n}\le4^n$. Summing over dyadic intervals gives $\sum_{p\le y}(\log p)/p=O(\log y)$. Hence
\[
  \log\prod_{p\le y}\frac{1-p^{-s}}{1-p^{-1}}
        \le 2\sum_{p\le y}\frac{1-p^{1-s}}p
        \le 2(s-1)\sum_{p\le y}\frac{\log p}p=O(1).
\]
The finite Euler product $\prod_{p\le y}(1-p^{-s})^{-1}$ is at most $\zeta(s)\le1+1/(s-1)$ by integral comparison. Combining the bounds proves the estimate.

\phantomsection\section*{Appendix B.\quad Reproducing the finite checks}
\addcontentsline{toc}{section}{Appendix B. Reproducing the finite checks}
Run the following command with a standard Python 3 interpreter, with assertions enabled.
\begin{center}\texttt{python verify\_power2.py}\end{center}
The script computes the endpoints of every image in \eqref{eq:P}, verifies the row sums, and checks all twelve drift identities in Lemma~\ref{lem:recur} using exact rational arithmetic. It also enumerates the two orbits in \eqref{eq:val} through modulus $2^{15}$, and tests the seed and affine identities in \eqref{eq:path1}--\eqref{eq:path2} for $1\le k\le16$. The proofs for arbitrary $k$ are algebraic. No numerical density estimates enter the argument.

\clearpage
\pdfbookmark[2]{Python listing (verify\_power2.py)}{pythonlisting}
\noindent\textbf{Appendix B.\quad Python listing}\hfill\textcolor{citationblue}{\texttt{verify\_power2.py}}\par
\smallskip\hrule
\begingroup
\fontsize{9.5}{11.1}\selectfont
\begin{verbatim}
"""Exact finite checks for the six-state return code and residue identities.
Python standard library only. The limit and measure arguments are not checked here.
"""
from fractions import Fraction as R
from itertools import product
e=list(map(R,["1/3","4/9","1/2","5/9","2/3","7/9","1"]))
for a,g,mean in [(3,["-2/3","-14/3","-22/3","-10/3","-2","0"],R(-1,3)),
                 (4,["15/44","21/11","-173/22","-71/22","-9/22","0"],R(1,11))]:
    g=list(map(R,g))
    m=[4,a,3,3,2,2]
    for i,b in enumerate(m):
        lo,hi=b*e[i]-1,b*e[i+1]-1
        assert lo in e and hi in e
        p=[(y-x)/(hi-lo) if lo<=x and y<=hi else R(0) for x,y in zip(e,e[1:])]
        assert sum(p)==1
        assert {4:2,3:-3,2:1}[b]+sum(x*y for x,y in zip(p,g))-g[i]==mean
        assert abs(g[i])<8
    print('Exact drift:',a,mean)
for n in range(2,16):
    for x in [1,3]:
        v=x
        seen=set()
        for _ in range(2**(n-2)):
            seen.add(v)
            v=(9*v-4)%(2**n)
        assert v==x and seen==set(range(x,2**n,4))
print('Odd residue orbits checked through 2^15')
for k in range(1,17):
    c=2**k
    D={3}|{2**j for j in range(1,k+1)}
    for x,y in product(D,D):
        if x!=y and x*y>c:
            assert x*y-c in D or (x*y-c)%c==0
    for a in D:
        for n in (1,2,3,5):
            z=a*n-1
            assert z%2 or z%6==2
print('Seed and residue checks passed for k=1,...,16')
# Verify the normalized paths for k=1 and the k>=2 parameter formulas.
for k in range(1,17):
    c=2**k
    available={2,3,4,c,2*c,3*c}
    if k==1: available.add(16)
    else: available.add(c//2)
    # Each tuple denotes the affine form dx+e, a positive slope, and its multiplier.
    for x,y,a,b in [((4,-3),(2,-1),1,2), ((2,-1),(8,-5),4,1),
                    ((4,-1),(12,-3),3*c,c), ((12,-3),(6,-1),1,2),
                    ((6,-1),(24,-4),2*c if k>1 else 16,c//2 if k>1 else 4),
                    ((24,-4),(8,-1),1,3)]:
        assert all(v==1 or v in available for v in (a,b))
        for d,h in [x,y]:
            assert (d%2==0 and h%2==1) or (d%6==0 and h%6==2)
        # 1 stands for the identity instead of T_1.
        assert (a*x[0],a*x[1]-int(a!=1))==(b*y[0],b*y[1]-int(b!=1))
print('Both corrected affine paths checked for k=1,...,16')
\end{verbatim}
\endgroup
\hrule

\clearpage\phantomsection\section*{Lean formalization}
\addcontentsline{toc}{section}{Lean formalization}
The Lean~4 proof of~\eqref{eq:main} is available as \texttt{Dyadic.natural\_density} in \texttt{Solution.lean}.
\par\noindent{\footnotesize\urlstyle{sf}\url{https://github.com/maradona20200204/GeneralizeCompactGroup}\par}
\par\noindent{\footnotesize\urlstyle{sf}\url{https://github.com/maradona20200204/GeneralizeCompactGroup/blob/HEAD/Solution.lean}\par}

\phantomsection\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}
The author thanks Si Miao for providing the computational resources used in this work.

\phantomsection\section*{Declaration}
\addcontentsline{toc}{section}{Declaration}
This research draft was developed with OpenAI Codex. The proposed argument has not been independently refereed.

\phantomsection\end{document}